\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,booktabs,hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Ftwo}{F_2}
\newcommand{\Mcal}{\mathcal M}
\newcommand{\fro}[1]{\lVert #1\rVert_F}
\newcommand{\opnorm}[1]{\lVert #1\rVert_{\mathrm{op}}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}

\title{Three conjectures on the first two graph eigenvalues}
\author{Idris Ali Shaik}
\address{Independent researcher, Dubai, United Arab Emirates}
\date{}

\begin{document}
\begin{abstract}
Let \(\lambda_1(G)\geq\lambda_2(G)\) be the two largest adjacency eigenvalues
of a finite simple graph \(G\) on at least two vertices.
We resolve the three conjectures appearing as 1.15--1.17 in Kannan, Kumar
and Pragada. First, for every noncomplete graph, we prove
\(\lambda_1(G)^2+\lambda_2(G)^2\leq
2\sum_{e\in E(G)}(1-1/c(e))\), where \(c(e)\) is the largest order of a
clique containing \(e\).
Second, we construct connected \(K_5-e\)-free graphs of arbitrarily large
size that violate the exact color-critical bound proposed by Li, Liu
and Zhang. Third, for every fixed \(F\) with \(\chi(F)=r+1\geq3\), we prove,
uniformly over \(F\)-free graphs with \(m=e(G)\to\infty\),
\[
 \lambda_1(G)^2+\lambda_2(G)^2
 \leq2\left(1-\frac1r\right)m-\frac{r-2}{r}\Delta(G)+o_F(m),
\]
where \(\Delta(G)\) is the maximum degree.
The coefficient of the degree term is best possible.
The arguments use the half-plane complete-positivity theorem of Coutinho,
Liu, Spier, Tang and Zhang, together with an explicit connected construction,
weighted clique removal and spectral separation of vertices of high degree.
Theorems~\ref{thm:local}--\ref{thm:asymptotic} are formalized in Lean 4
and registered as PALOMAR-2026-10-15-000015 v1,
PALOMAR-2026-10-16-000012 v1 and PALOMAR-2026-10-17-000005 v1,
respectively.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

Throughout, graphs are finite and simple, and a forbidden copy is a subgraph
that need not be induced. Write \(m=e(G)\), let \(\Delta(G)\) be the maximum
degree, and order the adjacency eigenvalues as
\(\lambda_1(G)\geq\cdots\geq\lambda_n(G)\).
For an edge \(e\), define \(c_G(e)\) to be the largest number of vertices in
a clique containing \(e\). The subscript is omitted when the graph is clear.
All edge sums are unordered unless both vertex indices are displayed.
Our graphs may be disconnected; \cite{KKP} assumes connectedness unless
otherwise specified.

Bollob\'as and Nikiforov~\cite{BN07} conjectured that every noncomplete graph
satisfies
\[
 \lambda_1(G)^2+\lambda_2(G)^2
 \leq 2m\left(1-\frac1{\omega(G)}\right).
\]
The planar Gram results of Coutinho, Liu, Spier, Tang and Zhang~\cite{BNGram}
give this inequality and its extension to nonnegative edge weights.
Earlier cases include triangle-free graphs, proved by Lin, Ning and
Wu~\cite{LNW}, regular graphs, proved by Zhang~\cite{ZhangRegular}, and
graphs with few triangles, treated by Kumar and Pragada~\cite{KP}.
Coutinho, Spier and Zhang~\cite{CSZ} obtained general bounds with weaker
constants by conic programming.
Kannan, Kumar and Pragada~\cite{KKP} formulated a local refinement and an
asymptotic forbidden-subgraph extension. They also recorded an exact
color-critical conjecture of Li, Liu and Zhang~\cite{LLZ}. We prove the local
refinement and a stronger asymptotic estimate, and disprove the exact
color-critical statement.

Conjecture 1.15 of~\cite{KKP} reads:
\begin{quote}
For any graph \(G\neq K_n\), we have
\[
 \lambda_1^2(G)+\lambda_2^2(G)
 \leq\sum_{e\in E(G)}2\left(1-\frac1{c(e)}\right).
\]
\end{quote}
Our first result proves this inequality, including for disconnected graphs.

\begin{theorem}\label{thm:local}
If \(G\) is a noncomplete graph on at least two vertices, then
\begin{equation}\label{eq:local}
 \lambda_1(G)^2+\lambda_2(G)^2
 \leq 2\sum_{e\in E(G)}\left(1-\frac1{c(e)}\right).
\end{equation}
\end{theorem}

This proves Conjecture 1.15 of~\cite{KKP}. The corresponding one-eigenvalue
bound was proved by Liu and Ning~\cite{LNlocal}; its weighted extension is
given in~\cite{LNweighted}. In Section~\ref{sec:local} we prove the
nonnegative weighted form of Theorem~\ref{thm:local}. The scalar input is
Brada\v{c}'s local Motzkin--Straus inequality~\cite{Bradac}.
Its unweighted Tur\'an consequence was obtained independently by Malec and
Tompkins~\cite{MalecTompkins}.
The passage to two eigenvalues uses the complete-positivity theorem
from~\cite{BNGram}.

A graph is \emph{color-critical} if deleting some edge lowers its chromatic
number. Li, Liu and Zhang~\cite[Conjecture 5.4]{LLZ}, also recorded
as Conjecture 1.16 of~\cite{KKP}, asked whether every fixed color-critical
\(F\) with \(\chi(F)=r+1\geq4\) satisfies
\(\lambda_1(G)^2+\lambda_2(G)^2\leq2(1-1/r)m\)
for all \(F\)-free graphs of sufficiently large size.
Their formulation has no connectivity hypothesis.
Proposition~\ref{prop:disconnected-counterexample} gives a disconnected
counterexample for each \(r\geq3\).
The next theorem supplies connected counterexamples, so it also applies
under the default convention of~\cite{KKP}.

\begin{theorem}\label{thm:counterexample}
Let \(F=K_5-e=K_3\vee I_2\). For every integer \(s\geq3\), form \(G_s\) by
joining \(K_{s,s,s}\) and \(K_4\) with one edge.
Then \(F\) is color-critical with \(\chi(F)=4\), and \(G_s\) is connected
and \(F\)-free. Moreover, \(e(G_s)=3s^2+7\) and
\begin{equation}\label{eq:counterexample}
 \lambda_1(G_s)^2+\lambda_2(G_s)^2-\frac43 e(G_s)
 \geq\frac{656s^2-1366s+62}{3(37s-1)^2}>0.
\end{equation}
\end{theorem}

The obstruction persists for arbitrarily large \(m\).
Its positive excess has a lower bound tending to \(656/4107\).
Thus an asymptotic error of order \(o(m)\) cannot in general be replaced by zero.

Conjecture 1.17 of~\cite{KKP} reads:
\begin{quote}
For any \(F\)-free graph \(G\) where \(\chi(F)\geq3\), we have
\[
 \lambda_1^2(G)+\lambda_2^2(G)
 \leq2m\left(1-\frac1{\chi(F)-1}+o(1)\right).
\]
\end{quote}
The limiting parameter in \(o(1)\) is left implicit there.
We fix \(F\) and let \(m\to\infty\).
On connected graphs this is equivalent to letting the order tend to infinity,
since \(n-1\leq m\leq\binom n2\).
Our uniform edge formulation also allows arbitrary isolated vertices.
The case \(\chi(F)=3\) was proved in~\cite[Theorem 4.5]{KKP}.

Our main general theorem adds an optimal maximum-degree term.

\begin{theorem}\label{thm:asymptotic}
Fix a finite graph \(F\) with \(\chi(F)=r+1\geq3\), and put
\(\kappa=1-1/r\). For every \(\varepsilon>0\) there is a positive integer
\(M=M(F,\varepsilon)\) such that every \(F\)-free graph \(G\) with
\(m=e(G)\geq M\) has at least two vertices and satisfies
\begin{equation}\label{eq:asymptotic}
 \lambda_1(G)^2+\lambda_2(G)^2
 \leq2\left(1-\frac1r\right)m-\frac{r-2}{r}\Delta(G)+\varepsilon m.
\end{equation}
The threshold is independent of the order of \(G\), and \(G\) may be
disconnected.
\end{theorem}

The coefficient \(2\kappa-1=(r-2)/r\) is optimal even among connected graphs.
Indeed, the star \(K_{1,t}\), for \(t\geq2\), is \(F\)-free whenever
\(\chi(F)\geq3\). Its eigenvalues are \(\sqrt t\), \(0\) with multiplicity
\(t-1\), and \(-\sqrt t\), so
\[
 m=\Delta(G)=t,\qquad \lambda_1(G)^2+\lambda_2(G)^2=t.
\]
An estimate with degree coefficient \(c\) and a uniform \(o_F(m)\) error
would therefore give \(1\leq2\kappa-c+o(1)\) as \(t\to\infty\).
Hence \(c\leq2\kappa-1\).

Dropping the nonpositive degree term in~\eqref{eq:asymptotic} proves
Conjecture 1.17 of~\cite{KKP}.
For \(r\geq3\), the correction gives a strict asymptotic improvement when
\(\Delta(G)\) is a positive proportion of \(m\).
When \(\Delta(G)=o(m)\), the unspecified \(o_F(m)\) error may dominate
the degree term; the estimate supplies no general second-order expansion
in that regime.

Theorems~\ref{thm:local}, \ref{thm:counterexample} and
\ref{thm:asymptotic} are mechanically verified in Lean 4 with Mathlib
in the Palomar records~\cite{Software115,Software116,Software117},
respectively. The records permit only the standard axioms of propositional
extensionality, quotient soundness and classical choice.
Section~\ref{sec:formalization} gives the correspondence with the checked
Lean declarations.

For the proofs, define for every real symmetric matrix \(A\)
\[
 \Ftwo(A)=(\lambda_1(A)_+)^2+(\lambda_2(A)_+)^2,\qquad x_+=\max\{x,0\},
\]
with missing eigenvalues replaced by zero. This is the sum of the squares
of the two largest positive eigenvalues, padded with zeros.
Lemma~\ref{lem:conventions} identifies it with the ordered top-two square sum
for noncomplete graphs and for all sufficiently large \(F\)-free graphs.

The comparison with known bounds involves both the spectral statistic and the
forbidden graph. With \(\kappa=1-1/r\), the relevant edge bounds are:
\begin{center}
\small
\begin{tabular}{@{}p{0.40\textwidth}p{0.13\textwidth}p{0.39\textwidth}@{}}
\toprule
Source and forbidden graph & Quantity & Upper bound\\
\midrule
\cite{BNGram}: \(K_{r+1}\), \(r\geq2\) &
\(\Ftwo(A_G)\) & \(2\kappa m\)\\[3pt]
\cite{LLZESS}: arbitrary \(F\), \(r\geq2\), large \(m\) &
\(\lambda_1^2\) & \(2\kappa m+o_F(m)\)\\[3pt]
\cite{LLZ}: color-critical \(F\), \(r\geq3\), large \(m\) &
\(\lambda_1^2\) & \(2\kappa m\)\\[3pt]
Theorem~\ref{thm:asymptotic}: arbitrary \(F\), \(r\geq2\), large \(m\) &
\(\Ftwo(A_G)\) &
\(\begin{gathered}2\kappa m-(2\kappa-1)\Delta(G)\\{}+o_F(m)\end{gathered}\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(F\) is fixed with \(\chi(F)=r+1\), and the last remainder is uniform
over all \(F\)-free graphs.
The Perron-eigenvalue form of the asymptotic extension was already proved
by Li, Liu and Zhang~\cite[Theorem 1.2]{LLZESS}, and is recalled
in~\cite[Theorem 1.3]{LLZ}.
Their argument reduces a minimal counterexample to a dense graph using
Perron-vector estimates. Our argument instead uses a rank-two spectral
lift, weighted deletion and separation of high-degree vertices to control
both selected eigenvalues.
Liu, Sun, Wang and Wu~\cite{LSWW} prove the separate local walk conjecture
from~\cite{KKP}.
Li~\cite{LiEntropy} proves flat-probability-vector Tur\'an estimates and
uses an entropy argument to transfer weighted inequalities to the Perron
eigenvalue. Jayarajan, Kannan, Pragada and Roy~\cite{JKPR} obtain vertex-local
bounds for the full positive square energy
\(\sum_{\lambda_i(G)>0}\lambda_i(G)^2\); their budget is a sum over vertices.

The main difficulty in the asymptotic theorem is that \(n\) may be much larger
than \(\sqrt m\), and vertices of degree comparable to \(m\) can concentrate
the relevant eigenvectors. We first prove weighted clique removal for a flat
vertex measure. This gives the required Gram estimate when
\(\Delta(G)=o(m)\). We then separate a small set of vertices of high degree
by truncating the singular values of their incidence matrix. The separated
bipartite part costs at most one unit of spectral energy per edge, while
the residual graph costs \(2\kappa\). This difference produces the
maximum-degree term.

Section~\ref{sec:inputs} fixes the spectral conventions and states the Gram inputs.
Section~\ref{sec:local} proves Theorem~\ref{thm:local}, and
Section~\ref{sec:counterexample} proves Theorem~\ref{thm:counterexample}.
The asymptotic argument occupies Sections~\ref{sec:flat} and~\ref{sec:hubs}.
Section~\ref{sec:examples} gives equality examples, delocalization and a
lower bound on the remainder. Section~\ref{sec:formalization} identifies the
companion Lean statements.

\section{Spectral preliminaries and Gram inputs}\label{sec:inputs}

The positive-part convention allows the same matrix estimates to be used
before any noncompleteness assumption. The following comparison connects
these estimates with the ordered-eigenvalue statements.

\begin{lemma}\label{lem:conventions}
If \(G\) is noncomplete and has at least two vertices, then
\(\lambda_2(G)\geq0\) and
\(\Ftwo(A_G)=\lambda_1(G)^2+\lambda_2(G)^2\).
If \(F\) has \(t\geq2\) vertices, then every \(F\)-free graph with
\(m>\binom{t-1}{2}\) is noncomplete.
\end{lemma}

\begin{proof}
Two nonadjacent vertices give a zero \(2\times2\) principal adjacency
submatrix. Interlacing yields \(\lambda_2(G)\geq0\), proving the first
assertion. A complete graph on at least \(t\) vertices contains \(F\) as a
non-induced subgraph. A complete \(F\)-free graph thus has at most \(t-1\)
vertices and at most \(\binom{t-1}{2}\) edges.
\end{proof}

For real matrices of the same size, write
\(\ip{B}{C}=\tr(B^{\mathsf T}C)\),
\(\fro{B}^2=\ip{B}{B}\), and
\(\opnorm{B}\) for the operator norm.
Let \(J\) be the all-ones matrix.
A symmetric matrix \(C\) is \emph{completely positive} if
\(C=\sum_{a=1}^q p_a p_a^{\mathsf T}\) for finitely many entrywise
nonnegative vectors \(p_a\).
For a positive semidefinite matrix \(X\), define
\begin{equation}\label{eq:M}
 \Mcal(X)=X^{\circ2}+
 \sum_{i<j:X_{ij}<0}X_{ij}^2(e_i-e_j)(e_i-e_j)^{\mathsf T},
\end{equation}
where \(X^{\circ2}\) is the entrywise square.
Directly from this definition,
\begin{equation}\label{eq:M-properties}
 \Mcal(X)_{ij}=(X_{ij})_+^2\quad(i\ne j),
 \qquad
 \ip{J}{\Mcal(X)}=\fro{X}^2.
\end{equation}
Indeed, when \(X_{ij}<0\), the corresponding off-diagonal entry of
\(X^{\circ2}\) is cancelled by its correction term. Each correction term
has zero sum of entries.

Our only imported Gram result is the following half-plane theorem.
We cite the unrefereed repository manuscript~\cite{BNGram}; its pinned
Lean development contains a machine-checked proof under the declaration
\texttt{\detokenize{BN.matrix_theorem}}.
The rank-two estimate used after removal is derived from the localized
weighted bound in Theorem~\ref{thm:Gram} below.

\begin{theorem}[Coutinho--Liu--Spier--Tang--Zhang]\label{thm:CP}
Let \(z_1,\ldots,z_n\in\R^2\) lie in a closed half-plane whose boundary
contains the origin, and set \(X=(z_i^{\mathsf T}z_j)_{i,j}\).
Then \(\Mcal(X)\) is completely positive.
\end{theorem}

We will also use three standard consequences of the min--max principle.
Compression cannot increase the first or second positive eigenvalue, with
zero padding. For an orthogonal direct sum,
\(\Ftwo(C\oplus D)\leq\Ftwo(C)+\Ftwo(D)\).
Finally, if \(C,D\) have the same size and both operator norms are at most
\(L\), Weyl's inequality gives
\begin{equation}\label{eq:Lipschitz}
 |\Ftwo(C)-\Ftwo(D)|\leq4L\opnorm{C-D}.
\end{equation}
Here \(x\mapsto x_+^2\) is \(2L\)-Lipschitz on \([-L,L]\).
Zero padding also covers matrices of order less than two.

\section{The edge-localized bound}\label{sec:local}

The scalar certificate depends only on the clique number of each edge.
Its extension to completely positive matrices is immediate, so the main
spectral step is to choose a lift to which Theorem~\ref{thm:CP} applies.

\begin{lemma}[Brada\v{c}'s scalar inequality]\label{lem:scalar}
Define \(W_{ij}=c_G(ij)/(c_G(ij)-1)\) when \(ij\in E(G)\), and \(W_{ij}=0\)
otherwise. For every entrywise nonnegative vector \(y\),
\begin{equation}\label{eq:scalar}
 y^{\mathsf T}Wy\leq\left(\sum_i y_i\right)^2.
\end{equation}
Consequently, every completely positive matrix \(C\) satisfies
\begin{equation}\label{eq:CP-pairing}
 \ip{W}{C}\leq\ip{J}{C}.
\end{equation}
\end{lemma}

\begin{proof}
By homogeneity, it suffices to consider \(\sum_i y_i=1\).
Choose a maximizer of \(y^{\mathsf T}Wy\) on this compact simplex with
support of smallest possible size.
If two vertices \(i,j\) in its support are nonadjacent, transfer their
combined mass between them, keeping every other coordinate fixed.
Since \(W_{ii}=W_{jj}=W_{ij}=0\), the objective is affine in the transferred
mass. An endpoint of this interval is also a maximizer, contradicting
minimal support. Thus the support is a clique.

If its size is \(k\geq2\), every edge in the support has \(c_G(ij)\geq k\).
Since \(t/(t-1)\) decreases for \(t>1\),
\[
 y^{\mathsf T}Wy
 \leq\frac{k}{k-1}\sum_{i\ne j}y_i y_j
 =\frac{k}{k-1}\left(1-\sum_i y_i^2\right)
 \leq1.
\]
A support of size one gives zero. This proves~\eqref{eq:scalar}.
Apply it to each nonnegative vector in a completely positive
decomposition \(C=\sum_a p_a p_a^{\mathsf T}\) and sum, obtaining
\(\ip{W}{C}\leq\sum_a(\sum_i p_a(i))^2=\ip{J}{C}\).
\end{proof}

\begin{proposition}\label{prop:weighted-local}
Let \(B\) be symmetric, entrywise nonnegative, and zero on the diagonal,
with \(B_{ij}=0\) whenever \(ij\notin E(G)\). Then
\begin{equation}\label{eq:weighted-local}
 \Ftwo(B)\leq
 2\sum_{ij\in E(G)}\left(1-\frac1{c_G(ij)}\right)B_{ij}^2.
\end{equation}
\end{proposition}

\begin{proof}
Let \(S=\Ftwo(B)\). If \(S=0\), the assertion is immediate.
Otherwise choose a nonnegative unit Perron eigenvector \(u\), and form
\[
 X=\sum_{\ell}\lambda_\ell u_\ell u_\ell^{\mathsf T},
\]
where the sum consists of the two largest positive eigenvalues of \(B\),
or all positive eigenvalues if there are fewer than two; take \(u_1=u\).
At a multiple eigenvalue, the orthonormal choice is arbitrary.
The spectral theorem gives \(\ip{B}{X}=\fro{X}^2=S\).
The Gram vectors of \(X\) have the form
\((\sqrt{\lambda_1}u(i),\sqrt{\lambda_2}u_2(i))\), with a zero second
coordinate when needed. They lie in a common closed half-plane.
Theorem~\ref{thm:CP},~\eqref{eq:M-properties}, and
Lemma~\ref{lem:scalar} therefore give
\[
 T:=\sum_{i,j}W_{ij}(X_{ij})_+^2
 =\ip{W}{\Mcal(X)}
 \leq\ip{J}{\Mcal(X)}=S.
\]
Since \(B\) is entrywise nonnegative, weighted Cauchy--Schwarz on the
ordered edges yields
\[
 S\leq\sum_{i,j}B_{ij}(X_{ij})_+
 \leq\left(
    \sum_{i,j:ij\in E(G)}\frac{B_{ij}^2}{W_{ij}}
       \right)^{1/2}T^{1/2}.
\]
Squaring and dividing by \(S>0\) proves~\eqref{eq:weighted-local}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Apply Proposition~\ref{prop:weighted-local} to \(B=A_G\).
Lemma~\ref{lem:conventions} identifies \(\Ftwo(A_G)\) with the two ordered
eigenvalue squares.
\end{proof}

The rank-two Gram inequality of~\cite{BNGram} follows from
Proposition~\ref{prop:weighted-local} by the same variational argument.

\begin{theorem}[Rank-two Gram estimate]\label{thm:Gram}
Let \(r\geq2\). If \(\omega(H)\leq r\) and \(X\) is positive semidefinite
of rank at most two, then
\begin{equation}\label{eq:Gram}
 \sum_{i,j}(A_H)_{ij}(X_{ij})_+^2
 \leq \left(1-\frac1r\right)\fro{X}^2.
\end{equation}
\end{theorem}

\begin{proof}
Set \(Y_{ij}=(A_H)_{ij}(X_{ij})_+\) and
\[
 T=\fro{Y}^2=\ip{Y}{X}
   =\sum_{i,j}(A_H)_{ij}(X_{ij})_+^2.
\]
If \(T=0\), the result is immediate.
Let \(C\) and \(X_R\) be the compressions of \(Y\) and \(X\) to
\(R=\operatorname{ran}X\). Then \(X_R\succeq0\) and
\(\fro{X_R}=\fro{X}\). Writing \(C_+\) for the positive spectral part of
\(C\), positive semidefiniteness and Frobenius Cauchy--Schwarz give
\[
 \ip{Y}{X}=\ip{C}{X_R}\leq\ip{C_+}{X_R}
 \leq\fro{C_+}\fro{X}.
\]
The compression has order at most two, so interlacing yields
\(\fro{C_+}^2\leq\Ftwo(Y)\).
Every edge of \(H\) has \(c_H(ij)\leq r\).
Proposition~\ref{prop:weighted-local}, applied to \(Y\), therefore gives
\[
 T^2\leq\Ftwo(Y)\fro{X}^2
 \leq\left(1-\frac1r\right)T\fro{X}^2.
\]
Divide by \(T>0\).
The positive part in~\eqref{eq:Gram} is entrywise before squaring;
the proof imposes no half-plane condition on \(X\).
\end{proof}

\section{Color-critical counterexamples}\label{sec:counterexample}

A bounded component with an additional positive eigenvalue already
destroys the exact color-critical bound.

\begin{proposition}\label{prop:disconnected-counterexample}
For integers \(r\geq3\) and \(s\geq1\), put
\[
 F_r=K_{r+2}-e,\qquad
 D_{r,s}=K_{\underbrace{s,\ldots,s}_{r\text{ parts}}}
          \mathbin{\dot\cup}K_{r+1}.
\]
Then \(F_r\) is color-critical with \(\chi(F_r)=r+1\), and \(D_{r,s}\)
is \(F_r\)-free. Its edge count tends to infinity with \(s\), and
\begin{equation}\label{eq:disconnected-excess}
 \lambda_1(D_{r,s})^2+\lambda_2(D_{r,s})^2
 -2\left(1-\frac1r\right)e(D_{r,s})=1.
\end{equation}
\end{proposition}

\begin{proof}
The endpoints of the missing edge in \(F_r\) can share a color, and the
remaining \(r\) vertices form a clique. Thus \(\chi(F_r)=r+1\).
Delete an edge between two vertices of that clique. Its endpoints can
share a second color, leaving an \(r\)-coloring, so \(F_r\) is color-critical.

The graph \(F_r\) is connected, so a copy in \(D_{r,s}\) must lie in one
component. The multipartite component is \(r\)-colorable, whereas
\(K_{r+1}\) has fewer than \(r+2\) vertices.
Hence \(D_{r,s}\) is \(F_r\)-free.
Its two positive eigenvalues are \((r-1)s\) and \(r\), and
\[
 e(D_{r,s})=\frac{r(r-1)}2s^2+\frac{r(r+1)}2.
\]
Substitution gives
\[
 (r-1)^2s^2+r^2
 -\bigl((r-1)^2s^2+r^2-1\bigr)=1.
\]
\end{proof}

This refutes the unrestricted formulation in~\cite[Conjecture 5.4]{LLZ}.
To obtain connected examples for the convention of~\cite{KKP}, we join the
two components for \(r=3\) by one bridge.
A two-dimensional compression certifies the remaining excess without
computing the full spectrum.

\begin{proof}[Proof of Theorem~\ref{thm:counterexample}]
The graph \(F=K_3\vee I_2\) has chromatic number four.
Delete an edge of the core triangle. Its endpoints can then share one
color, the remaining core vertex takes a second color, and the two
independent vertices take a third. Hence \(F\) is color-critical.

Let \(T=K_{s,s,s}\), let \(a\) be a vertex in its first part, and join \(a\)
to a vertex \(b\) of a disjoint \(K_4\).
The resulting graph \(G_s\) is connected and has \(3s^2+7\) edges.
Every edge of \(F\) lies in a triangle, whereas the bridge \(ab\) lies in
no triangle of \(G_s\). An \(F\)-copy cannot use this bridge.
Since \(F\) is connected, a copy avoiding the bridge would lie entirely
in \(T\) or entirely in \(K_4\). The first possibility contradicts
\(\chi(F)=4\), and the second contradicts \(v(F)=5\).
Thus \(G_s\) is \(F\)-free.

Write \(A=A_{G_s}\).
Let \(U\) equal one on \(T\) and zero on \(K_4\).
Define \(V(a)=s-1\), let \(V=-1\) on the other \(s-1\) vertices in the
first part of \(T\), let \(V=0\) on the other two parts, and let \(V=3s\)
on every vertex of \(K_4\).
Direct summation gives
\begin{align}
 U^{\mathsf T}V&=0,&
 \|U\|^2&=3s,&
 \|V\|^2&=s(37s-1),\label{eq:vector-norms}\\
 U^{\mathsf T}AU&=6s^2,&
 U^{\mathsf T}AV&=3s,&
 V^{\mathsf T}AV&=s(114s-6).\label{eq:vector-forms}
\end{align}
For the last identity, the internal contribution of \(T\) is zero,
the \(K_4\) contribution is \(108s^2\), and the bridge contributes
\(6s(s-1)\).

Compression to the orthonormal vectors
\(U/\sqrt{3s}\) and \(V/\sqrt{s(37s-1)}\) gives
\begin{equation}\label{eq:compression}
 C_s=
 \begin{pmatrix}
  2s & \sqrt{3/(37s-1)}\\
  \sqrt{3/(37s-1)} & (114s-6)/(37s-1)
 \end{pmatrix}.
\end{equation}
Its trace is positive, and
\[
 \det C_s=\frac{228s^2-12s-3}{37s-1}>0.
\]
Both compression eigenvalues are therefore positive.
Interlacing and~\eqref{eq:compression} imply
\begin{align}
 \lambda_1(G_s)^2+\lambda_2(G_s)^2
 &\geq\tr(C_s^2)\notag\\
 &=4s^2+\frac{(114s-6)^2}{(37s-1)^2}
          +\frac6{37s-1}.\label{eq:compression-energy}
\end{align}
Subtracting \(4(3s^2+7)/3\) gives the rational expression in
\eqref{eq:counterexample}.
Its numerator \(P(s)=656s^2-1366s+62\) satisfies
\(P(3)=1868\) and
\(P(s+1)-P(s)=1312s-710>0\) for \(s\geq3\).
This proves the strict inequality. Finally, \(3s^2+7\) is unbounded,
so no edge threshold can make the proposed exact bound hold for this \(F\).
\end{proof}

\section{Weighted removal and flat Gram matrices}\label{sec:flat}

Fix \(F\) with \(\chi(F)=r+1\geq3\), and write \(\kappa=1-1/r\).
We first replace clique-freeness by \(F\)-freeness when the diagonal mass of
a Gram matrix is spread over many vertices.
The deletion statement below is stronger than the scalar estimate needed
for one probability vector: it retains a clique-free graph on which the
rank-two Gram theorem can be applied.

We use the ordinary graph removal lemma in its labelled form:
for a fixed graph \(K\) and every \(\xi>0\), there is \(\delta>0\)
such that a graph on \(N\) vertices with at most
\(\delta N^{v(K)}\) labelled copies of \(K\) can be made \(K\)-free
by deleting at most \(\xi N^2\) edges; see~\cite[Theorem 1.1]{ConlonFox}.
We apply this only to \(K=K_{r+1}\).
The labelled and unlabelled versions differ by a constant depending only on \(K\).
For \(\rho>0\), choose a valid labelled \(K_k\)-removal threshold
\(\delta_k(\rho)\in(0,1]\) with unordered deletion budget \(\rho N^2\).

\begin{lemma}[Weighted clique removal]\label{lem:weighted-removal}
For every \(\varepsilon>0\) there is \(\eta=\eta(F,\varepsilon)>0\)
with the following property.
If \(G\) is \(F\)-free and \(p\) is a probability vector on \(V(G)\)
with \(\max_i p_i\leq\eta\), then \(G\) has a spanning
\(K_{r+1}\)-free subgraph \(G_0\) such that
\begin{equation}\label{eq:weighted-removal}
 \sum_{ij\in E(G)\setminus E(G_0)}p_i p_j\leq\varepsilon.
\end{equation}
Writing \(k=r+1\) and \(t=v(F)\), one may take
\[
 \eta(F,\varepsilon)=
 \frac{\delta_k(\varepsilon/2)^{\,t^k}}{2\binom t2}.
\]
\end{lemma}

\begin{proof}
Put \(k=r+1\) and \(t=v(F)\).
For a graph \(J\), let \(t_p(J,G)\) be the probability that a map obtained
by independently sampling every vertex image from \(p\) is a homomorphism.
Every homomorphism \(F\to G\) identifies two vertices, since \(G\) is
\(F\)-free. A union bound gives
\begin{equation}\label{eq:collision}
 t_p(F,G)\leq\binom t2\sum_i p_i^2\leq\binom t2\max_i p_i.
\end{equation}

Cloning a vertex into \(t\) pairwise nonadjacent twins replaces a conditional
factor \(h\) by \(h^t\). More precisely, condition on all other vertex
images, let \(g\in\{0,1\}\) indicate their edge requirements, and let
\(h\in[0,1]\) be the conditional probability of meeting the adjacency
requirements of the vertex being cloned.
The original and cloned densities are \(\mathbb E[gh]\) and
\(\mathbb E[gh^t]\). Jensen's inequality gives
\(\mathbb E[gh^t]=\mathbb E[(gh)^t]\geq(\mathbb E[gh])^t\).
Clone the \(k\) original vertices of \(K_k\), one after another.
Writing \(K_k(t)\) for the complete \(k\)-partite graph with \(t\) vertices
in each part, we obtain
\begin{equation}\label{eq:cloning}
 t_p(K_k(t),G)\geq t_p(K_k,G)^{t^k}.
\end{equation}
A proper \(k\)-coloring embeds \(F\) into \(K_k(t)\), so
\(t_p(K_k(t),G)\leq t_p(F,G)\).
Equations~\eqref{eq:collision} and~\eqref{eq:cloning} therefore make
\(t_p(K_k,G)\) arbitrarily small by making \(\max p_i\) sufficiently small.

First fix a deletion tolerance \(\rho>0\) and suppose \(p\) is rational.
Ignore its zero coordinates, and replace vertex \(i\) by \(Np_i\)
independent clones, for a sufficiently large common multiple \(N\).
Place all edges between clone classes corresponding to edges of \(G\).
The resulting graph \(B\) has \(K_k\)-homomorphism density \(t_p(K_k,G)\).
A clique homomorphism into a loopless graph is injective, so the ordinary
removal lemma gives a \(K_k\)-free subgraph \(B'\subseteq B\) after at
most \(\rho N^2\) edge deletions whenever
\(\max_i p_i\leq\delta_k(\rho)^{\,t^k}/\binom t2\).

Independently choose one uniformly random clone of every original
positive-weight vertex. Use the edges of \(B'\) between these representatives
to define a subgraph of \(G\), and isolate the original zero-weight vertices.
This graph is \(K_k\)-free.
If \(d_{ij}\) edges were deleted between two clone classes, the probability
that the representative pair is missing is
\(d_{ij}/(N^2p_i p_j)\).
The expected unordered deletion cost is thus exactly
\[
 \sum_{ij\in E(G):p_i p_j>0}
 p_i p_j\frac{d_{ij}}{N^2p_i p_j}
 =\frac{\sum d_{ij}}{N^2}\leq\rho.
\]
Some choice of representatives has cost at most this expectation.

For a real probability vector, take \(\eta\) as displayed in the statement.
Approximate \(p\) by a rational probability vector \(p'\) with the same
support, \(\max_i p'_i\leq2\eta\), and \(\|p-p'\|_1\leq\varepsilon/4\).
Apply the rational assertion with \(\rho=\varepsilon/2\); the bound
\(2\eta=\delta_k(\varepsilon/2)^{\,t^k}/\binom t2\) permits this.
For every set \(E_0\) of unordered pairs,
\begin{equation}\label{eq:measure-approximation}
 \left|\sum_{ij\in E_0}p_i p_j-\sum_{ij\in E_0}p'_i p'_j\right|
 \leq\sum_{i,j}|p_i p_j-p'_i p'_j|
 \leq2\|p-p'\|_1.
\end{equation}
The resulting \(p\)-cost is at most
\(\varepsilon/2+2\|p-p'\|_1\leq\varepsilon\).
\end{proof}

\begin{lemma}[Flat Gram estimate]\label{lem:flat-Gram}
For every \(\varepsilon>0\) there is \(\eta=\eta(F,\varepsilon)>0\)
such that, whenever \(G\) is \(F\)-free and \(X\ne0\) is positive
semidefinite of rank at most two with
\(\max_i X_{ii}/\tr X\leq\eta\), one has
\begin{equation}\label{eq:flat-Gram}
 \sum_{i,j}(A_G)_{ij}(X_{ij})_+^2
 \leq(\kappa+\varepsilon)\fro{X}^2.
\end{equation}
\end{lemma}

\begin{proof}
Set \(w_i=X_{ii}\), \(\ell=\tr X>0\), and \(p_i=w_i/\ell\).
Positive semidefiniteness gives \(X_{ij}^2\leq w_iw_j\).
Apply Lemma~\ref{lem:weighted-removal} with deletion cost
\(\varepsilon/4\).
The loss in the ordered sum in~\eqref{eq:flat-Gram} is at most
\(2\ell^2(\varepsilon/4)\).
Since \(\rank X\leq2\), Cauchy--Schwarz on its nonnegative eigenvalues gives
\(\ell^2\leq2\fro{X}^2\).
The loss is therefore at most \(\varepsilon\fro{X}^2\).
On the retained \(K_{r+1}\)-free graph, apply Theorem~\ref{thm:Gram}.
\end{proof}

The diagonal of the positive spectral lift is controlled directly by the
vertex degrees. This avoids a cutoff between large and small eigenvalues
and gives a uniform low-degree statement.

\begin{lemma}[Low maximum degree]\label{lem:low-degree}
For every \(\varepsilon>0\) there is \(\delta=\delta(F,\varepsilon)>0\)
such that every \(F\)-free graph \(G\) with \(m>0\) and
\(\Delta(G)\leq\delta m\) satisfies
\begin{equation}\label{eq:low-degree}
 \Ftwo(A_G)\leq2(\kappa+\varepsilon)m.
\end{equation}
\end{lemma}

\begin{proof}
Let \(A=A_G\), and form its full two-positive-eigenvalue lift
\[
 Z=\sum_{\ell}\lambda_\ell u_\ell u_\ell^{\mathsf T},
 \qquad S=\fro{Z}^2=\Ftwo(A).
\]
If \(S\leq m\), then \(S\leq2\kappa m\), since \(\kappa\geq1/2\).
Assume \(S>m\).
The matrix \(Z^2\) is a spectral truncation of \(A^2\), so
\(Z^2\preceq A^2\).
For every vertex \(v\),
\[
 Z_{vv}^2\leq(Z^2)_{vv}\leq(A^2)_{vv}=d(v),
 \qquad
 \tr Z\geq\sqrt S.
\]
Consequently,
\begin{equation}\label{eq:lift-flatness}
 \frac{\max_v Z_{vv}}{\tr Z}
 \leq\sqrt{\frac{\Delta(G)}{S}}
 \leq\sqrt{\frac{\Delta(G)}m}.
\end{equation}
Choose \(\delta=\eta^2\), where \(\eta\) is the threshold in
Lemma~\ref{lem:flat-Gram} for this \(\varepsilon\).
Since \(\ip{A}{Z}=S\) and \(A\) is entrywise nonnegative,
Cauchy--Schwarz on the \(2m\) ordered edges gives
\[
 S^2\leq
 \left(\sum_{i,j}A_{ij}(Z_{ij})_+\right)^2
 \leq2m\sum_{i,j}A_{ij}(Z_{ij})_+^2
 \leq2m(\kappa+\varepsilon)S.
\]
Divide by \(S>0\).
\end{proof}

\section{Separating vertices of high degree}\label{sec:hubs}

Lemma~\ref{lem:low-degree} applies to the part of the graph left after a
suitable degree cutoff. The next estimate isolates the spectral contribution
of the removed vertices. Its error depends on the interaction of the
residual adjacency matrix with the incidence matrix, which can be small
even when the incidence matrix itself has large norm.

\begin{lemma}[Spectral separation]\label{lem:separation}
Let \(G\) have \(m>0\) edges, let \(H\subseteq V(G)\) have \(h\) vertices,
and let \(D=A_{G-H}\).
Put \(\Delta_0=\Delta(G-H)\) and \(q=e(H,V(G)\setminus H)\).
Then
\begin{equation}\label{eq:separation}
 \Ftwo(A_G)\leq\Ftwo(D)+q+
 4\sqrt2\,m\left[
     3\left(\frac{2h\Delta_0}{m}\right)^{1/4}
       +\frac h{\sqrt m}\right].
\end{equation}
When \(h\Delta_0=0\), the fourth-root term is zero.
\end{lemma}

\begin{proof}
Write
\[
 A_G=\begin{pmatrix} A_H&B\\ B^{\mathsf T}&D\end{pmatrix},
 \qquad \widehat B=B/\sqrt m,\qquad\widehat D=D/\sqrt m.
\]
For \(i\in H\) and \(j\notin H\), the entry
\((DB^{\mathsf T})_{ji}\) is at most \(d_{G-H}(j)\). Thus
\begin{equation}\label{eq:interaction}
 \opnorm{\widehat D\widehat B^{\mathsf T}}^2
 \leq\fro{\widehat D\widehat B^{\mathsf T}}^2
 \leq\frac{h\sum_j d_{G-H}(j)^2}{m^2}
 \leq\frac{2h\Delta_0}{m}.
\end{equation}

First suppose \(a=(2h\Delta_0/m)^{1/4}>0\).
Truncate the singular value decomposition of \(\widehat B\), retaining
exactly the singular values greater than \(a\), and denote the result by \(B_1\).
Let \(P\) be the orthogonal projection onto the retained right singular
space and \(Q=I-P\).
Then \(\opnorm{\widehat B-B_1}\leq a\).
If \(B_1=U\Sigma V^{\mathsf T}\) on the retained spaces, then
\(P=VV^{\mathsf T}\) and
\[
 \widehat D P
 =\widehat D\widehat B^{\mathsf T}U\Sigma^{-1}V^{\mathsf T}.
\]
The identity is vacuous if the retained space is zero.
By~\eqref{eq:interaction},
\begin{equation}\label{eq:projection}
 \opnorm{\widehat D P}\leq
 \frac{\opnorm{\widehat D\widehat B^{\mathsf T}}}{a}\leq a.
\end{equation}
Define
\[
 A_0=\begin{pmatrix}0&B_1\\B_1^{\mathsf T}&Q\widehat DQ\end{pmatrix}.
\]
Since
\(\widehat D-Q\widehat DQ=P\widehat D+Q\widehat DP\),
its operator norm is at most \(2a\).
Also \(\opnorm{A_H}\leq h\), and hence
\begin{equation}\label{eq:separation-error}
 \opnorm{A_G/\sqrt m-A_0}\leq h/\sqrt m+3a.
\end{equation}

The bipartite block with incidence matrix \(B_1\) acts on the coordinates indexed by \(H\)
together with \(\operatorname{ran}P\).
The block \(Q\widehat DQ\) acts on the orthogonal space
\(\operatorname{ran}Q\).
The positive eigenvalues of the bipartite block are the singular values of
\(B_1\), so its \(\Ftwo\)-value is at most
\(\fro{B_1}^2\leq\fro{\widehat B}^2=q/m\).
Compression and the direct-sum inequality give
\begin{equation}\label{eq:separated-energy}
 \Ftwo(A_0)\leq q/m+\Ftwo(D)/m.
\end{equation}
Both \(A_G/\sqrt m\) and \(A_0\) have operator norm at most \(\sqrt2\).
For the first, use \(\fro{A_G}^2=2m\).
For the second, use the orthogonal splitting above,
\(\opnorm{B_1}\leq\fro{\widehat B}=\sqrt{q/m}\leq1\),
and \(\opnorm{\widehat D}\leq\sqrt2\).
Apply~\eqref{eq:Lipschitz} with \(L=\sqrt2\), and then
\eqref{eq:separation-error} and~\eqref{eq:separated-energy}.
Multiplication by \(m\) proves~\eqref{eq:separation}.

If \(h=0\), the assertion is immediate.
If \(h>0\) and \(\Delta_0=0\), then \(D=0\).
Take \(B_1=\widehat B\) without truncation and take \(A_0\) to be its
bipartite adjacency block. Only the error \(h/\sqrt m\) remains.
The same norm comparison proves the boundary case.
\end{proof}

A dyadic cutoff makes both terms in the separation error small, uniformly
over all graphs of a given size.

\begin{lemma}[Choice of the separated set]\label{lem:dyadic}
For \(m\geq16\), put \(j_\ast=\lfloor(\log_2 m)/4\rfloor\).
Every graph with \(m\) edges has a set \(H\) containing a maximum-degree
vertex such that
\begin{equation}\label{eq:dyadic}
 1\leq h=|H|\leq m^{1/4},\qquad
 \frac{h\Delta(G-H)}m\leq\frac4{j_\ast+1}.
\end{equation}
\end{lemma}

\begin{proof}
Order the original degrees as \(d_1\geq d_2\geq\cdots\), padding by zeros.
For \(h=2^j\) with \(j\geq1\),
\[
 h\,d_{h+1}\leq
 2\sum_{i=h/2+1}^{h}d_i.
\]
These blocks are disjoint as \(j\) varies, and the \(j=0\) term
\(d_2\) is at most \(2d_1\).
Therefore
\[
 \sum_{j=0}^{j_\ast}2^j d_{2^j+1}\leq2\sum_i d_i=4m.
\]
Choose \(h=2^j\) minimizing \(h d_{h+1}\), and let \(H\) consist of the
\(h\) highest-degree vertices.
There are enough vertices, since
\(n\geq\sqrt{2m}\geq m^{1/4}\).
Every residual degree is at most \(d_{h+1}\), proving~\eqref{eq:dyadic}.
\end{proof}

\begin{proof}[Proof of the bound in Theorem~\ref{thm:asymptotic}]
Choose \(H\) by Lemma~\ref{lem:dyadic}, and put
\[
 m'=e(G-H),\qquad q=e(H,V(G)\setminus H),\qquad e_H=e(G[H]).
\]
Thus \(m=m'+q+e_H\).
Write
\[
 \beta_m=\frac4{\lfloor(\log_2m)/4\rfloor+1},
 \qquad
 \zeta_m=4\sqrt2\left[3(2\beta_m)^{1/4}+m^{-1/4}\right].
\]
The separation estimate gives
\begin{equation}\label{eq:uniform-separation}
 \Ftwo(A_G)\leq\Ftwo(A_{G-H})+q+\zeta_m m,
 \qquad \zeta_m\longrightarrow0.
\end{equation}

We claim that, for every \(\sigma>0\), all sufficiently large \(m\)
satisfy
\begin{equation}\label{eq:residual}
 \Ftwo(A_{G-H})\leq2\kappa m'+\sigma m,
\end{equation}
uniformly over \(F\)-free \(G\).
Choose \(\alpha>0\) with \(2(1-\kappa)\alpha\leq\sigma\).
If \(m'\leq\alpha m\), then
\[
 \Ftwo(A_{G-H})\leq2m'
 \leq2\kappa m'+\sigma m.
\]
If \(m'>\alpha m\), then, since \(h\geq1\),
\[
 \frac{\Delta(G-H)}{m'}
 \leq\frac{\beta_m}{\alpha}\longrightarrow0.
\]
Apply Lemma~\ref{lem:low-degree} with parameter \(\sigma/2\).
For all sufficiently large \(m\), its conclusion is
\(\Ftwo(A_{G-H})\leq2\kappa m'+\sigma m'\leq2\kappa m'+\sigma m\).
This proves~\eqref{eq:residual}, including the case \(m'=0\).

Set \(c=2\kappa-1\geq0\).
Since \(H\) contains a maximum-degree vertex, every edge incident to this
vertex is counted among the \(q+e_H\) edges incident to \(H\).
Hence \(q+e_H\geq\Delta(G)\).
Combining~\eqref{eq:uniform-separation} and~\eqref{eq:residual}, we obtain
\begin{align*}
 \Ftwo(A_G)
 &\leq 2\kappa m'+q+(\sigma+\zeta_m)m\\
 &=2\kappa m-c(q+e_H)-e_H+(\sigma+\zeta_m)m\\
 &\leq2\kappa m-c\Delta(G)+(\sigma+\zeta_m)m.
\end{align*}
Given \(\varepsilon>0\), take \(\sigma=\varepsilon/2\) and then choose
\(M(F,\varepsilon)\) large enough for~\eqref{eq:residual} and
\(\zeta_m\leq\varepsilon/2\) to hold whenever \(m\geq M\).
This proves the uniform estimate for \(\Ftwo(A_G)\).
Increase \(M\), if necessary, so that
\(M\geq16\) and \(M>\binom{v(F)-1}{2}\).
Lemma~\ref{lem:conventions} then identifies \(\Ftwo(A_G)\) with the ordered
top-two square sum for every graph under consideration, proving
\eqref{eq:asymptotic}.
\end{proof}

\section{Equality examples and near extremality}\label{sec:examples}

Stars establish the optimal coefficient in the introduction.
Mixtures of a regular multipartite component and a star also attain the
degree-penalized expression, with both components carrying a positive
proportion of the edges.

Let \(T=K_{s,\ldots,s}\) have \(r\) equal parts, and put
\(G=T\mathbin{\dot\cup}K_{1,M}\) and \(a_r=r(r-1)/2\).
This graph is \(r\)-colorable and has \(m=a_rs^2+M\) edges.
Its only positive eigenvalues are \((r-1)s\) and \(\sqrt M\).
If \(M\geq(r-1)s\), then \(\Delta(G)=M\), and
\begin{equation}\label{eq:sharpness}
 \Ftwo(A_G)=(r-1)^2s^2+M
 =2\kappa m-(2\kappa-1)\Delta(G).
\end{equation}
Taking \(M=\lfloor\theta s^2\rfloor\), for fixed \(\theta>0\), gives
\(\Delta(G)/m\to\theta/(a_r+\theta)\).
Thus equality in this expression occurs along sequences with any prescribed
limiting degree-to-edge ratio in \((0,1)\), as well as the star endpoint \(1\).

For \(r\geq3\), the positive degree coefficient also constrains
asymptotically extremal graphs.

\begin{corollary}\label{cor:delocalization}
Fix \(F\) with \(\chi(F)=r+1\geq4\).
If \(G_j\) are \(F\)-free, \(m_j=e(G_j)\to\infty\), and
\(\Ftwo(A_{G_j})/(2m_j)\to\kappa\), then
\(\Delta(G_j)=o(m_j)\).
For the full two-positive-eigenvalue lift \(Z_j\),
\[
 \frac{\max_v(Z_j)_{vv}}{\tr Z_j}\longrightarrow0.
\]
Every selected unit eigenvector whose eigenvalue is at least a fixed
positive multiple of \(\sqrt{m_j}\) satisfies
\(\max_v |u_j(v)|^2\to0\).
\end{corollary}

\begin{proof}
For all sufficiently large \(j\), Lemma~\ref{lem:conventions} identifies
\(\Ftwo(A_{G_j})\) with the ordered top-two square sum.
Theorem~\ref{thm:asymptotic}, in uniform little-oh form, gives
\[
 (2\kappa-1)\Delta(G_j)
 \leq2\kappa m_j-\Ftwo(A_{G_j})+o_F(m_j)=o(m_j).
\]
Now use~\eqref{eq:lift-flatness} with
\(\Ftwo(A_{G_j})\sim2\kappa m_j\).
For a unit adjacency eigenvector, the eigenvector equation and
Cauchy--Schwarz give
\[
 \lambda^2 u(v)^2
 =\left(\sum_{w\sim v}u(w)\right)^2
 \leq d(v)\sum_{w\sim v}u(w)^2\leq d(v).
\]
The asserted eigenvector bound follows.
\end{proof}

For \(r=2\), stars satisfy \(\Ftwo(A_G)=m\) and \(\Delta(G)=m\).
The central coordinate of their unit Perron vector has squared magnitude
\(1/2\). Thus neither the degree conclusion nor diagonal flatness extends
to this boundary.

Disconnected equality examples are also essential.
For positive integers \(s,t\), the graph
\[
 K_{\underbrace{s,\ldots,s}_{r\text{ parts}}}
 \ \dot\cup\
 K_{\underbrace{t,\ldots,t}_{r\text{ parts}}}
\]
has exactly two positive eigenvalues and satisfies both
\(\Ftwo(A_G)=2\kappa e(G)\) and equality in~\eqref{eq:local}.
These examples, already noted in~\cite{KKP}, allow two components of
different regularities. The degree and lift conclusions above therefore
leave room for more than one multipartite component.

\begin{remark}\label{rem:remainder}
Balanced complete multipartite graphs already force a square-root lower
bound on the remainder in the degree-penalized estimate.
Fix \(F\) with \(\chi(F)=r+1\geq4\), and suppose
\(E:\mathbb N\to\R\) satisfies
\[
 \Ftwo(A_G)\leq2\left(1-\frac1r\right)m
             -\frac{r-2}{r}\Delta(G)+E(m)
\]
for every \(F\)-free graph with sufficiently many edges.
For \(s\geq2\), the balanced complete \(r\)-partite graph \(T_r(rs)\)
is \(F\)-free and has
\[
 \begin{gathered}
 m_s=\frac{r(r-1)}2s^2,\qquad
 \Delta(T_r(rs))=(r-1)s,\\
 \Ftwo(A_{T_r(rs)})=(r-1)^2s^2
                  =2\left(1-\frac1r\right)m_s.
 \end{gathered}
\]
Consequently, for all sufficiently large \(s\),
\begin{equation}\label{eq:remainder-lower}
 \begin{aligned}
 E(m_s)&\geq\frac{(r-2)(r-1)}r\,s,\\
 \liminf_{s\to\infty}\frac{E(m_s)}{\sqrt{m_s}}
 &\geq\frac{r-2}{r}\sqrt{\frac{2(r-1)}r}.
 \end{aligned}
\end{equation}
For \(r=3\), this constant is \(2/(3\sqrt3)\).
Thus an \(o(\sqrt m)\) remainder is impossible for every fixed forbidden
graph of chromatic number at least four.
The connected \(K_5-e\)-free construction gives the same leading constant
along \(m=3s^2+7\), with an additional bounded contribution.
\end{remark}

\section{Formalization}\label{sec:formalization}

The Palomar records~\cite{Software115,Software116,Software117} verify
Theorems~\ref{thm:local}, \ref{thm:counterexample} and
\ref{thm:asymptotic}, respectively, together with the companion statements
listed below. Each record preserves the formal statements, proofs and
immutable source version.

\begin{center}
\small
\begin{tabular}{@{}p{0.24\textwidth}p{0.71\textwidth}@{}}
\toprule
Mathematical statement & Lean declaration\\
\midrule
Theorem~\ref{thm:local} &
\texttt{\detokenize{LocalBN.edgeLocalizedNoncompleteUnordered}}\\[4pt]
Theorem~\ref{thm:counterexample} &
\texttt{\detokenize{KKP.connected_counterexample_family}}\\
Arbitrarily large counterexamples &
\texttt{\detokenize{KKP.unbounded_connected_counterexamples}}\\[4pt]
Theorem~\ref{thm:asymptotic} &
\texttt{\detokenize{KKP117.strengthened_ordered_asymptotic}}\\
Positive-eigenvalue form &
\texttt{\detokenize{KKP117.strengthened_asymptotic}}\\
\bottomrule
\end{tabular}
\end{center}

The packages use Lean \(4.35.0\)-rc3 with Mathlib. The selected proofs are
checked by Lean's kernel and the independent kernels NanoDa and Con-Ron,
under the standard axiom policy stated above. The formal statements retain
the uniform \(\varepsilon\)--\(M\) quantifiers.
The asymptotic formalization proves the clique-removal and spectral inputs
and uses the proved BN Gram theorem. The written proof derives that estimate
in Theorem~\ref{thm:Gram} from Proposition~\ref{prop:weighted-local}.
The coefficient's optimality, Proposition~\ref{prop:disconnected-counterexample}
and the additional examples and consequences in Section~\ref{sec:examples}
are established by the written arguments.

\section*{AI assistance}
OpenAI ChatGPT and Codex assisted with mathematical exploration, Lean
formalization, manuscript preparation and review. The author reviewed the
AI-assisted material and takes full responsibility for the manuscript.

\end{document}